\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.23,0.21,0.49}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Recovering Hamilton--Jacobi Profiles and Concentration Laws from One Linear Resolvent},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\KL}{\operatorname{KL}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ee}{\mathrm e}
\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\op}{\mathrm{op}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\|#1\|}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cF}{\mathcal F}

\newcommand{\Tr}{\operatorname{tr}}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries SPECTRAL THEORY AND PDE}
\par\vspace{11pt}
{\raggedright\noindent\color{ink}\fontsize{22}{25}\selectfont\bfseries
Recovering Hamilton--Jacobi Profiles\\
and Concentration Laws from\\
One Linear Resolvent\par}
\vspace{8pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\medskip
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\medskip
\noindent\textbf{Abstract.}
Consider a nonnegative smooth potential $V$ of minimum zero on a torus.
Let $E_0$ be the lowest energy of $-h^2\Delta+V$. We recover two
observables of the nonlinear equation
\[
           \lambda z-h\Delta z+|\nabla z|^2=V-E_0
\]
from a compression of one linear resolvent. A formula involving principal
submatrices gives $z$ with vanishing uniform error. A finite entropy
minimization gives the normalized density proportional to $\exp(-2z/h)$
with vanishing $L^1$ error. The zero set can be arbitrary. The discount
may tend to zero on any scale, including zero itself with a specified
normalization. In the case of finitely many nondegenerate wells a separate
reduction uses matrices of size equal to the number of wells.

\bigskip
\noindent{\bfseries\color{ink}The underlying obstruction}\par\smallskip
\noindent A result for positive resolvents is at the center of the argument.
Repeated transfers through a region of operator norm strictly below one
cannot support a positive fixed point there without incoming mass.
A semigroup inequality bounds that incoming mass using a single transfer.
If the spectral formula still fails, the limiting logarithmic amplitudes
on the surviving set must cover a set of positive Lebesgue measure.
For smooth $V$, restriction to successively lower-dimensional sets rules
this out. A separate example shows failure for a smooth operator whose
limiting values fill an interval.

\bigskip
\noindent{\bfseries\color{ink}Where to start}\par\smallskip
\noindent Section~\ref{sec:matrix} gives the prescription.
Sections~\ref{sec:powers} and \ref{sec:cut} contain the operator argument
independently of the differential equation.
Section~\ref{sec:finite} gives the reduction for isolated wells, and
Section~\ref{sec:examples} treats discrete systems and the failure example.

\newpage

\section{A single matrix for the two observables}\label{sec:matrix}

Let $V\ge0$ be smooth on the flat torus $\T^d$, with $\min V=0$.
The volume is one. Put
\[
  Z=V^{-1}(0),\qquad H=-h^2\Delta+V,\qquad
  E_0=\min\operatorname{spec}(H),\qquad A=H-E_0.
\]
Thus $E_0$ is the ground energy. For $\lambda>0$ the profile $z$
is the periodic solution of
\begin{equation}\label{eq:hj}
  \lambda z-h\Delta z+|\nabla z|^2=V-E_0 .
\end{equation}
For $\lambda=0$ use the same equation with $\min z=0$. Define
\begin{equation}\label{eq:observables}
 \psi=\ee^{-z/h}/\|\ee^{-z/h}\|_2,\qquad
 \rho_q=\psi^q\dd x\big/\int\psi^q\dd x\qquad(q>0).
\end{equation}
We let $h\downarrow0$, with an arbitrary choice $\lambda=\lambda(h)\ge0$
tending to zero. No continuity of this choice is assumed.

\smallhead{The linear input}
Set $s=\max(\lambda,\exp(-1/h^2))$ and
\begin{equation}\label{eq:R}
             R=R_s=s(A+s)^{-1}.
\end{equation}
The small floor only serves to include zero discount in the same prescription.
Divide the torus into equal cubes $Q_i$ of side $\ell=1/\lceil h^{-2}\rceil$
and volume $v=\ell^d$. Use the isometry $J$ from Euclidean coordinates to
piecewise constant functions taking $e_i$ to $v^{-1/2}\one_{Q_i}$. Form
\begin{equation}\label{eq:M}
                    M=J^*RJ.
\end{equation}
This symmetric positive definite contraction has strictly positive entries.
All matrix expressions below use the exact linear input. They can be ill
conditioned when the discount is extremely small.

\smallhead{Profile prescription}
For a point $x$ take the set $I(x)$ of cells meeting $B(x,h)$.
Define for each cell $j$
\[
 r_j(x)=-h\log\sum_{i\in I(x)} M_{ji},\qquad
 S_x(t)=\{j:r_j(x)\le t\}.
\]
For a set of indices $S$ write $M_S$ for the principal submatrix. Put
\begin{equation}\label{eq:prescription}
 b(S)=\frac{1}{\|M_S\|_{\op}}-1,\quad b(\varnothing)=+\infty,\qquad
 B_h(x)=\inf_{t\ge0}\big\{t+b(S_x(t))\big\}.
\end{equation}
The infimum uses only the threshold zero and the nonnegative values in
the sorted list of the $r_j(x)$. Each norm is the largest eigenvalue.

\smallhead{Mass prescription}
Choose any global minimizer $a_h$ over nonnegative unit vectors of
\begin{equation}\label{eq:massobjective}
 \cJ_h(a)=\frac{2}{h}\ip{a}{(M^{-1}-I)a}
       +\sum_j a_j^2\log(a_j^2/v),\qquad 0\log0=0 .
\end{equation}
The predicted density is $(Ja_h)^2$.

\begin{thm}[One linear resolvent]\label{thm:both}
For every smooth $V$ as above, including arbitrary zero sets,
\begin{equation}\label{eq:conclusion}
   \|B_h-z\|_\infty\longrightarrow0,\qquad
   \int_{\T^d}\big|(Ja_h)^2-\psi^2\big|\dd x\longrightarrow0 .
\end{equation}
The second assertion holds for every $o(1)$-minimizer in
\eqref{eq:massobjective}. Both conclusions hold for $C^2$ potentials
if $Z$ is finite, without nondegeneracy. More generally the mass assertion
requires only $C^2$, and the profile assertion uses the sparsity condition
in Lemma~\ref{lem:sparse} below.
\end{thm}

The theorem is an asymptotic characterization. In particular it applies when
there are several subsequential limits. It does not assert that the matrix
has fixed size, that minimizing \eqref{eq:massobjective} is convex, or that a
fixed working precision suffices. Section~\ref{sec:finite} gives a fixed-size
version for finitely many nondegenerate wells. There it is convenient to
evaluate the same resolvent family at two different shifts.

\section{Compactness and the size of the critical image}\label{sec:prelim}

Here $V\in C^2$. The positive periodic ground state of $H$ is denoted by
$\phi$, with $\|\phi\|_2=1$. We use the form domain $H^1(\T^d)$ and real
functions. The following facts also fix the normalization at very small
discount.

\begin{lem}\label{lem:pre}
The profiles are uniformly bounded and equi-Lipschitz. Every uniform limit
$u$ has $\min u=0$ and satisfies
\begin{equation}\label{eq:dom}
  |u(\gamma(1))-u(\gamma(0))|\le
  \int_0^1\sqrt{V(\gamma(t))}\,|\dot\gamma(t)|\dd t
\end{equation}
on absolutely continuous paths. One has $-h\log\psi=z+o(1)$ uniformly.
Replacing $\lambda$ by $s$ in the two observables changes $z$ by $o(1)$
in the uniform norm and $\psi$ by $o(1)$ in $L^2$.
\end{lem}
\begin{proof}
For $h,\lambda>0$, set $v=\exp(-(z+E_0/\lambda)/h)$. It solves
$H v+h\lambda v\log v=0$ with ordered positive barriers
$\exp(-\max V/(h\lambda))$ and $1$. Adding a sufficiently large constant
multiple of $v$ on both sides makes the iteration monotone on this interval.
The maximum principle and elliptic compactness yield a solution, unique
by applying the maximum principle to the difference in \eqref{eq:hj}.
For $\lambda=0$ use the log of $\phi$. We use the usual elliptic regularity
of positive solutions at fixed parameters. The transform gives
\begin{equation}\label{eq:eigen}
              A\psi=\lambda z\psi,\qquad A\ge\lambda z
\end{equation}
in the sense of quadratic forms, by positivity of the eigenfunction.

A test supported on scale $\sqrt h$ about any zero gives $E_0=O(h)$.
At extrema, $-E_0\le\lambda z\le\max V-E_0$. At a maximum of
$P=|\nabla z|^2$, differentiation and the trace inequality give
\[
  0\ge h|D^2 z|^2+\lambda P-\nabla z\cdot\nabla V,\qquad
  (P+\lambda z-V+E_0)^2\le d h\sqrt P\,\|\nabla V\|_\infty .
\]
This bounds the Lipschitz norm. For positive discount
$\int z\phi^2\le0\le\int z\psi^2$ by \eqref{eq:eigen}, giving boundedness.
Along a convergent subsequence the probability $\psi^2\dd x$ concentrates
on the minimum set of the limit by elementary comparison of exponentials.
The two inequalities therefore imply $\min u=0$. Integrating on a ball
of radius $h$ around a minimum now gives the asserted logarithmic estimate.
For zero discount the same statements use the chosen normalization.

Passing to smooth touching tests shows that $u$ solves $|\nabla u|^2=V$
in the viscosity sense. A Lipschitz subsolution satisfies the gradient
bound at differentiability points, by the first-order test argument.
Mollification and integration along paths give \eqref{eq:dom}.

It remains to justify the floor. The spectral gap of $H$ is at least
$\exp(-C/h)$ for small $h$. Indeed
$\ip{v}{Av}=h^2\int\phi^2|\nabla(v/\phi)|^2$, and the weighted
Poincaré inequality follows from the unweighted one at a loss at most
$\max\phi^2/\min\phi^2\le\exp(C'/h)$ by the Lipschitz bound at zero
discount. For $\lambda\le\exp(-1/h^2)$, \eqref{eq:eigen} and positivity
therefore give $\|\psi-\phi\|_2\le\exp(-1/(3h^2))$ for small $h$.
The corresponding log profiles differ by $o(1)$ uniformly. Otherwise,
on a fixed ball along a subsequence one density amplitude would exceed the
other by a factor at least $\exp(c/h)$, with the larger at least
$\exp(-C/h)$, contradicting the $L^2$ estimate. This proves the assertion
also at the upper endpoint of the replacement interval.
\end{proof}

We keep $\lambda$ for the input discount and $s$ for the positive
shift in \eqref{eq:R}. In the proofs below $z,\psi$ denote the solution
and normalized state at discount $s$. The preceding lemma transfers the
conclusions back to the original observables, including at $\lambda=0$.

\begin{lem}[Sparsity of the limiting heights]\label{lem:sparse}
If $V$ is smooth, every function satisfying \eqref{eq:dom} obeys
\begin{equation}\label{eq:sparse}
                 \dim_{\rm H}u(Z)=0 .
\end{equation}
The same conclusion is immediate if $Z$ is countable. For the proof of
the profile formula it suffices that $u(Z)$ have Lebesgue measure zero for every
subsequential profile limit.
\end{lem}
\begin{proof}
Work locally and induct on the dimension of a smooth coordinate patch.
Pullback along a smooth parametrization only introduces a bounded factor
in \eqref{eq:dom} on smaller patches. At zeros where every derivative of
the pulled-back $V$ vanishes, Taylor's theorem on line segments gives
$|u(x)-u(y)|\le C_N|x-y|^N$ for every $N$ on compact subpatches of
this flat set. Covering by small cubes gives image dimension zero.

Group the other zeros by the first nonzero derivative order $k$ and by
a multi-index realizing it. A derivative of order $k-1$ vanishes throughout
each group and has nonzero gradient at its points. By the implicit
function theorem the group is covered by countably many smooth hypersurface
patches. Restrict the original nonnegative function and the path bound
to these patches and apply induction. Dimension zero starts the induction.
\end{proof}

We give the proof under this weaker null-image hypothesis. No assumption
about the number of connected components of $Z$ is needed.

\section{An inequality for repeated positive transfers}\label{sec:powers}

The next estimate requires neither a differential operator nor a finite
set of minima. It compares all short strings of positive transfers to
one transfer. Keeping the factorial in the proof is important.

Let $A\ge0$ be self-adjoint on a real $L^2$ space with positivity preserving
semigroup. Put $R=s(A+s)^{-1}$ for any $s>0$. Both $A,s$ may depend on $h$.
Write $P$ for multiplication by the indicator of a measurable set, $Q=I-P$.
Suppose
\begin{equation}\label{eq:outer}
             \|RQ\|_{\op}=o(1),\qquad 0\le W\le C
\end{equation}
where $W$ acts by multiplication. Define the operator on $P L^2$
\begin{equation}\label{eq:return}
 L=PRWP+PRWQ(I-QRWQ)^{-1}QRWP.
\end{equation}
All terms preserve positivity. The inverse is the convergent geometric
series for small $h$. In particular $\|L-PRWP\|_{\op}=o(1)$.
If $\psi=RW\psi$, then $P\psi=L P\psi$.

\begin{lem}[Power comparison]\label{lem:power}
For nonnegative $f,g$ of norm at most one, $D>0$, any integer $l\ge1$
and any $s>0$,
\begin{equation}\label{eq:power}
 \ip{f}{R^l g}\le
  \frac{(D/h)^{l-1}}{(l-1)!}\ip{f}{R g}+2^l\ee^{-D/(2h)} .
\end{equation}
Consequently for any $M>0$ there is $C_M$ such that, for every fixed
sufficiently small $\eta>0$, $N=\lceil\eta/h\rceil$ and all sufficiently
small $h$,
\begin{equation}\label{eq:strings}
 \sum_{k=1}^N \ip{R f}{L^k P g}\le
   \exp\left(\frac{C_M\eta\log(1/\eta)}h\right)
          \ip{f}{R P g}+\ee^{-M/h}.
\end{equation}
The same bound holds with $f$ in place of $R f$ on the left.
If $\psi\ge0$, $\norm{\psi}_2=1$ and $\psi=RW\psi$, it also holds with
$\ip{f}{\psi}$ on the left and $\psi$ in place of $g$ on the right.
\end{lem}
\begin{proof}
The spectral theorem and the gamma integral give
\[
 R^l=\frac{1}{(l-1)!}\int_0^\infty t^{l-1}\ee^{-t}\ee^{-tA/s}\dd t.
\]
Use positivity below $D/h$, and contraction plus
$\ee^{-t}\le\ee^{-D/(2h)}\ee^{-t/2}$ above it. This proves
\eqref{eq:power}.

Expand the geometric series. A string of $l$ factors $R$ contributing
to $L^k$ has $k$ arrivals in $P$ and $l-k$ in $Q$.
Equivalently it is a product $P R W P_1 R W P_2\cdots R W P_l$
with $P_i\in\{P,Q\}$, $P_l=P$, and exactly $k$ of the $P_i$ equal to $P$.
There are at most $2^l$ strings even after summing over $k$.
Each has norm at most $C^l\|RQ\|^{l-k}$, with $C$ increased to at least one.
For $l>2N$ the tails are smaller than $\exp(-M'/h)$ for any fixed $M'$
when $h$ is sufficiently small, since $l-k\ge l/2$.

For $l\le2N$, positivity bounds the pairing by
$C^l\ip{f}{R^{l+1}P g}$, or by the version with $l$ instead of $l+1$.
Apply \eqref{eq:power} with $D=4(M+1)$. The terms from the tail of the
gamma integral are summable within $\ee^{-M/h}/2$ for small $\eta$.
The sum of the remaining coefficients is at most
$\exp(C_M\eta\log(1/\eta)/h)$, by $j!\ge(j/\ee)^j$ for $j\ge1$.
This proves both versions of \eqref{eq:strings}.

Finally, expanding $\psi=RWP\psi+RWQ\psi$ until the first visit to
$P$ produces the series $\sum_{l\ge1}(RWQ)^{l-1}RWP\psi$.
The identical estimates with a single arrival give the last assertion.
\end{proof}

There is a useful converse use of this inequality. If a region has restricted
operator norm at most $\theta<1$, then staying there for $N$ visits costs
a factor $\theta^N$. To support a positive fixed point the missing contribution
must come from outside. Inequality~\eqref{eq:strings} can rule this out with
a single exponential bound, even if an individual step between nearby points
has no positive limiting cost. This is the role of the next section.

\begin{cor}[Dependence on the required accuracy]\label{cor:variable}
There is a constant $C_0$ depending only on the bound for $W$ such that
for fixed $M>0$ and $0<\eta<c_0 M$ with an absolute restriction on
$c_0$ depending only on the same bound, and for all sufficiently small $h$,
\begin{equation}\label{eq:variable}
 \sum_{j=1}^{\lceil\eta/h\rceil}\ip{f}{L^j P g}
 \le\exp\left(\frac{C_0\eta(1+\log(M/\eta))}{h}\right)
              \ip{f}{R P g}+\ee^{-M/h}\norm{f}_2\norm{P g}_2 .
\end{equation}
This holds for arbitrary nonnegative $L^2$ tests.
\end{cor}
\begin{proof}
Normalize the two tests and repeat the proof with $D=4M$. For
$l\le 2\lceil\eta/h\rceil$ the coefficient sum is bounded by the exponential
in \eqref{eq:variable} using $j!\ge(j/\ee)^j$ and increasing $C_0$.
The remaining coefficient of $\ee^{-2M/h}$ is $\exp(O_C(\eta)/h)$.
Choose $c_0$ small enough to absorb this factor and the geometric tail.
The threshold for $h$ can depend on both fixed parameters.
\end{proof}

\section{A spectral formula on a compact space}\label{sec:cut}

We first isolate a real-variable fact. The inequality compares two nearby
levels whose associated minima are much closer than the levels themselves.

\begin{lem}[Choosing the level]\label{lem:record}
Let $u,r$ be nonnegative continuous functions on a nonempty compact space
$K$ with $|u(K)|=0$ in Lebesgue measure. Write
\[
 a=\min_K(r+u),\qquad q_*=\min_{\{r+u=a\}}u,\qquad t_*=a-q_*,
 \qquad m(t)=\min_{\{r\le t\}}u
\]
using $+\infty$ for an empty set.
For any $\delta>0$ there is $T\in(t_*,t_*+\delta)$ such that $q=m(T)$ satisfies
\begin{align}
  T+q&\le a+\delta,\qquad
  r(y)+u(y)\ge T+q+\kappa(r(y)-T)\quad(r(y)\ge T),\label{eq:future}\\
  m(T-\gamma)&=q+o(\gamma)
       \quad\text{along some }\gamma\downarrow0.\label{eq:past}
\end{align}
Here $\kappa\in(0,1/2)$ may depend on $\delta$.
\end{lem}
\begin{proof}
Put $F(t)=t+m(t)$ for $t\ge t_*$. Then $F(t_*)=a$, $F(t)>a$ for
$t>t_*$, and $F(t+s)\le F(t)+s$ for $s\ge0$. The first two claims follow
from the definition of $q_*$. Compactness makes $m$ lower semicontinuous,
so $\inf_{t\ge t_*+\delta}F(t)>a$. Choose $\kappa\in(0,1/2)$ so small
that $G(t)=F(t)-\kappa(t-t_*)$ still has infimum strictly greater than
$a$ on that half-line. This is possible since $m$ is nonnegative.
For each level $c$ in a nonempty interval just above $a$, below both that
infimum and $a+\delta/2$, take the last $T\ge t_*$ with $G(T)\le c$.
Then $G(T)=c$ by the one-sided increment bound, and $G(t)>c$ for $t>T$.
This proves \eqref{eq:future}. On the set of these $T$, the map
$T\mapsto G(T)$ is increasing and $1$-Lipschitz. Its image contains an
interval, so this set has positive outer length.

On the exceptional set where \eqref{eq:past} fails, group the points by
integers $m_0,n\ge1$ for which
$m(T-\gamma)-m(T)\ge\gamma/m_0$ whenever $0<\gamma<1/n$.
Subdivide each group into countably many sets of diameter less than $1/n$.
On each such set $m$ has a Lipschitz inverse. Its domain lies in
$u(K)$, so these sets have zero length. Their union has zero length.
This proves the lemma.
\end{proof}

\subsection{The abstract statement}
Work on a compact metric space with a full-support probability measure.
Continue with the operators of Section~\ref{sec:powers} along a sequence
$h\downarrow0$. Suppose $P$ restricts to sets $U_h$ approaching a nonempty
compact $K$ in the following sense,
\begin{equation}\label{eq:U}
 \sup_{y\in U_h}\dist(y,K)\to0,\qquad
 h\log |U_h\cap O|\to0\quad\text{for every open }O\text{ meeting }K .
\end{equation}
Here $|\cdot|$ denotes the probability measure. Let $\psi>0$ be a unit vector
with $\psi=RW\psi$, and let $f=f_h\ge0$ have norm at most one. Suppose
\begin{align}
 -h\log\psi&\to u,\qquad -h\log(R f)\to r,\qquad W\to1+u
      &&\text{uniformly},\label{eq:uniform}\\
 \|W^{1/2} R W^{1/2}\|_{\op}&\le1,\qquad
       -h\log\ip{f}{\psi}\to a .\label{eq:bound}
\end{align}
The limits $u,r$ are continuous. They are nonnegative by the norm bounds
and full support. Essential uniform convergence suffices. For a measurable
set $D$, let $P_D$ denote restriction by its indicator and put
\[
             b_R(D)=\|P_D R P_D\|_{\op}^{-1}-1
\]
with value $+\infty$ if the norm is zero.

\begin{thm}[Spectral recovery from level sets]\label{thm:abstract}
If $u(K)$ has Lebesgue measure zero, then for any measurable $r_h$ converging uniformly
to $r$,
\begin{equation}\label{eq:abstract}
   a=\min_K(r+u)=
   \lim_{h\downarrow0}\inf_{t\ge0}
       \big\{t+b_R(\{r_h\le t\})\big\}.
\end{equation}
The same formula holds with $\{r_h\le t\}\cap U_h$ inside $b_R$.
\end{thm}

\begin{proof}
\emph{The two lower bounds.}
The identity $\ip{f}{\psi}=\ip{R f}{W\psi}$ and full support give
$a=\min(r+u)$ over the entire space. The last part of
Lemma~\ref{lem:power} and \eqref{eq:U} give
\[
 a\ge\min\{\min_K(r+u)-C_M\eta\log(1/\eta),M\}.
\]
Take $M>a+1$ and then $\eta\downarrow0$ to get the first equality
in \eqref{eq:abstract}. On $\{r_h\le t\}$ one has
$W\ge 1+a-t-o(1)$ uniformly in $t$. From \eqref{eq:bound}, testing with
$W^{-1/2}$ times a function supported on this set gives
$b_R(\{r_h\le t\})\ge a-t-o(1)$ whenever $a-t>0$.
Nonnegativity of $b_R$ handles the other thresholds.

\emph{If the upper bound fails.}
Suppose, after extraction, that the infimum is at least $a+4\delta$
for some $\delta>0$. Use Lemma~\ref{lem:record} on $K$ and fix $T,q,\kappa$
from there. Put $D=\{r_h\le T\}$. In either version
$b_R(D\cap U_h)\ge q+3\delta$. In the restricted version this
follows by testing the threshold $T$. In the unrestricted version
the same test gives $b_R(D)\ge q+3\delta$, and further compression
cannot increase the norm. Split $U_h$ into the following three sets,
\[
 C=U_h\cap D\cap\{u\le q+\delta\},\qquad
 E=U_h\setminus D,\qquad
 H=(U_h\cap D)\setminus C .
\]
Only the compression to $D\cap U_h$ is used in the next estimate,
so the argument applies also to the restricted version of the formula.
The return operator \eqref{eq:return} satisfies
\begin{equation}\label{eq:strict}
  \|P_C L P_C\|_{\op}\le
       \frac{1+q+\delta+o(1)}{1+q+3\delta}+o(1)\le\theta<1
\end{equation}
for fixed $\theta$ and small $h$. Uniform convergence and compactness imply
\[
 \|P_C\psi\|_2\le\ee^{(-q+o(1))/h},\qquad
 \|P_H\psi\|_2\le\ee^{(-q-\delta+o(1))/h},\qquad
 \ip{R f}{P_E\psi}\le\ee^{(-T-q+o(1))/h}.
\]
Indeed limit points from $C$ belong to $K\cap\{r\le T\}$, and those from
$E$ to $K\cap\{r\ge T\}$. Use \eqref{eq:future} for the latter.

\emph{Forcing a contribution inside the cut.}
Choose a small $\gamma$ from \eqref{eq:past} and write
$m(T-\gamma)=q+\xi_\gamma$ with $\xi_\gamma=o(\gamma)$.
Take a point in $K$ with $r\le T-\gamma$ and $u=q+\xi_\gamma$.
There is an open neighborhood $O$ of this point where $r<T-3\gamma/4$
and $u<q+\xi_\gamma+\gamma^2$. For small $h$ we have
$J_h=O\cap U_h\subset C$ and
\begin{equation}\label{eq:seed}
 \ip{\one_{J_h}}{\psi}\ge\ee^{(-q-\xi_\gamma-\gamma^2-o(1))/h},
 \qquad \one_{J_h}\le\ee^{(T-\gamma/2)/h} R f .
\end{equation}
The first inequality uses \eqref{eq:U}. Keep $\gamma$ fixed while sending
$h$ to zero.

\emph{Separating exits by amplitude.}
Partition $E$ by the nonnegative integer $j$ such that
$j\gamma\le(q-u)_+<(j+1)\gamma$, writing $E_j$ for each part. There
are finitely many parts for fixed $\gamma$. On limit points of $E_j$
in $K$, \eqref{eq:future} gives
\[
  r+u\ge T+q+\kappa j\gamma .
\]
Indeed $r\ge T$, and if $j\ge1$ then $r-T\ge q-u\ge j\gamma$.
Consequently
\begin{align}
  \|P_{E_j}\psi\|_2 &\le\exp((-q+(j+1)\gamma+o(1))/h),\label{eq:tailnorm0}\\
  \ip{\one_{J_h}}{R P_{E_j}\psi}
      &\le\exp((-q-\gamma/2-\kappa j\gamma+o(1))/h).\label{eq:onejump}
\end{align}
For \eqref{eq:onejump}, use the second
bound in \eqref{eq:seed} and self-adjointness, then apply
\eqref{eq:power} with $l=2$ to
$\ip{f}{R^2 P_{E_j}\psi}$. The cutoff $D$ can be taken larger than
$4(T+2q+2)$ since $j\gamma\le q$ on nonempty parts.

\emph{Exhausting the possible contributions.}
Take $\eta=\sigma\gamma$ with fixed sufficiently small $\sigma>0$
and $N=\lceil\eta/h\rceil$. Iterating $P\psi=L P\psi$ on $C$ gives, with
$L_C=P_C L P_C$,
\[
 P_C\psi=L_C^N P_C\psi+
       \sum_{l=0}^{N-1} L_C^l P_C L(P_E+P_H)\psi .
\]
Pair with $\one_{J_h}$. The first term contributes at most
$\exp((-q-\eta|\log\theta|+o(1))/h)$ by \eqref{eq:strict}. The terms
visiting $H$ contribute at most $O(1)\exp((-q-\delta+o(1))/h)$
by the geometric series. By positivity the terms visiting $E_j$ are
bounded by the left side of \eqref{eq:variable} with tests $\one_{J_h}$
and $P_{E_j}\psi$. Take $M=(j+3)\gamma$. The last term there is at most
$\exp((-q-2\gamma+o(1))/h)$ by \eqref{eq:tailnorm0}.
In the first term, choose $\sigma$, independently of $\gamma$, so that
\[
 C_0\sigma\big(1+\log((j+3)/\sigma)\big)
              \le 1/4+\kappa j/2\qquad(j\ge0).
\]
This is possible since $\log(j+3)$ grows sublinearly. Now
\eqref{eq:onejump} bounds the first term by
$\exp((-q-\gamma/4+o(1))/h)$. Finally choose $\gamma$ so small that
$\xi_\gamma+\gamma^2<\min(\sigma\gamma|\log\theta|,\delta,\gamma/4)$.
Every contribution contradicts the required total in \eqref{eq:seed}
after summing finitely many bounds and sending $h$ to zero. This proves
\eqref{eq:abstract}.
\end{proof}

\section{Recovering the entire profile}\label{sec:height}

We prove the first conclusion of Theorem~\ref{thm:both}. The ingredients
for the abstract theorem are verified here, including the dependence on
the point where the profile is evaluated.

\smallhead{Localization and the norm inequality}
The semigroup of $A$ preserves positivity by the heat equation comparison
principle. Set $W=1+z$, positive for small $h$ by Lemma~\ref{lem:pre}.
Equation~\eqref{eq:eigen} gives
\[
  \psi=RW\psi,\qquad R^{-1}=I+A/s\ge W.
\]
Thus $\|W^{1/2}R^{1/2}\|\le1$ and the norm inequality in
\eqref{eq:bound} follows. Use
\[
       U_h=\{V\le\sqrt{h+s}\},\qquad K=Z .
\]
These sets shrink to $Z$ and contain a ball of radius $h$ about each zero,
by the quadratic upper bound there. This gives \eqref{eq:U}.
For $v=R^{1/2}g$, $\|g\|_2\le1$, we have
$\ip{v}{Hv}\le E_0+s$, hence
\[
  \|Q R^{1/2}\|^2\le (E_0+s)/\sqrt{h+s}=o(1).
\]
In particular \eqref{eq:outer} holds by self-adjointness.

\smallhead{Uniform control of the probe}
Take any sequence of points $x_h\to x$. Let $f$ be the indicator of the union
of the cells in $I(x_h)$. Its support lies in $B(x_h,2h)$ for small $h$
and it equals one on $B(x_h,h)$. Thus along a subsequence with $z\to u$,
\begin{equation}\label{eq:probe}
             -h\log\ip{f}{\psi}\longrightarrow u(x).
\end{equation}
We show that $-h\log w$ for $w=R f$ has a uniformly convergent subsequence.
The positive function $w$ solves
\[
      -h^2\Delta w+(V-E_0+s)w=s f .
\]
On each ball of radius $h$ one has $\sup w\le C\inf w$, with $C$
independent of $s,h$ and the center. Indeed on a concentric double
ball avoiding the source use the homogeneous elliptic Harnack inequality
after rescaling by $h$. Otherwise the inhomogeneous version bounds the
supremum by $C(\inf w+s)$. Throughout the nearby region
$B(x_h,6h)$ we have $w\ge cs$. To see this use
\[
 w=s\int_0^\infty \ee^{-ts}\ee^{-tA} f\dd t
\]
on $1\le t\le2$. Semigroup comparison with the free heat equation times
$\exp(-t\max V)$ gives the bound from the heat of $B(x_h,h)$ at distance
at most $6h$. Indeed for $y\in B(x_h,6h)$ and $z'\in B(x_h,h)$
one term of the periodized heat kernel is at least
\[
 (4\pi h^2t)^{-d/2}\exp(-49/(4t))\ge c_d h^{-d}.
\]
Integration over the source ball cancels $h^{-d}$. The other factors
are bounded below uniformly for $1\le t\le2$ and $0<s\le1$. This
absorbs the additive $s$ in the inhomogeneous estimate even when the
discount is at the floor. Elliptic regularity and positivity give a
continuous representative for the logarithm.

Along a shortest geodesic from $y$ to $y'$ take at most
$2+\dist(y,y')/h$ steps of length at most $h$. Each costs at most
$h\log C$ in the scaled logarithm, so
\[
 |h\log w(y)-h\log w(y')|\le C'(\dist(y,y')+h).
\] The $L^2$ contraction and the local ratio bound give
$\sup w\le C h^{-d/2}$. Conversely $\ip{w}{\phi}=\ip{f}{\phi}\ge\exp(-C/h)$
by Lemma~\ref{lem:pre} at zero discount, so the log is uniformly bounded.
A finite-net argument gives uniform convergence after extraction, to a
continuous $r$. The sum in the definition of $r_j(x_h)$ equals
$v^{-1}\int_{Q_j}w$. Its scaled negative logarithm therefore converges
uniformly, as a function constant on cells, to the same $r$.

\smallhead{Compression does not change the answer}
Let $\Pi=JJ^*$. For $\|g\|_2\le1$ the form bound above and the Poincaré
inequality on cubes give
\begin{equation}\label{eq:compression}
  \|(I-\Pi)R g\|_2\le C\ell\|\nabla R g\|_2
                    \le C\ell\sqrt{E_0+s}/h=o(1).
\end{equation}
Consequently $\|R-\Pi R\Pi\|=o(1)$. For any union $D$ of cells indexed by
$S$, $\|M_S\|$ is the norm of the compression of $\Pi R\Pi$ to $D$.
It is at most $\|P_D R P_D\|$ and differs by $o(1)$ uniformly in $S$.
On all sets with $b_R(D)$ bounded the reciprocals therefore differ by $o(1)$.
A uniform finite upper bound for the relevant infima follows by taking
all cells, since $\|R\|=1$ and the cell log values are bounded.

Apply Theorem~\ref{thm:abstract} to these cell logs and use
Lemma~\ref{lem:sparse}. Equations~\eqref{eq:probe} and
\eqref{eq:compression} yield $B_h(x_h)\to u(x)$ on the extracted subsequence.
Every sequence of points and parameters admits this argument after extraction.
This proves uniform convergence of the error, including for probes chosen
after observing the matrix. \hfill$\square$

\section{Recovering the concentration law}\label{sec:mass}

This part is variational and does not use sparsity of the critical image.
Let $\tau=hs/2$, and write $\Ent(v^2)=\int v^2\log v^2$. For a real
unit vector in the form domain put
\[
           \cF(v)=\ip{v}{Av}/\tau+\Ent(v^2).
\]
The following two identities give the link to \eqref{eq:massobjective}.
\begin{align}
 \cF(v)-\cF(\psi)
     &=\frac{h^2}{\tau}\int\psi^2|\nabla(v/\psi)|^2
              +\KL(v^2\dd x\Vert\psi^2\dd x),\label{eq:freeid}\\
 \ip{a}{M^{-1}a}
     &=\min_{J^*w=a}\{\|w\|_2^2+\ip{w}{Aw}/s\}.\label{eq:schur}
\end{align}
Here $\KL$ denotes relative entropy. For the first identity,
$A\psi+\tau\log(\psi^2)\psi$ is a constant multiple of $\psi$ by
\eqref{eq:eigen}. Integrate by parts after writing $v=\psi(v/\psi)$.
The identity extends by $H^1$ approximation at fixed parameters using
a Sobolev exponent greater than two. For the second, the minimum is attained
by $w=RJ M^{-1}a$. Its inner product in the form of $R^{-1}$ with every
variation in the kernel of $J^*$ vanishes.

\smallhead{An entropy estimate}
If two probability densities have $L^{1+\sigma}$ norms bounded by a fixed
power of $1/h$ for some $\sigma>0$, and their $L^1$ distance is $O(h^c)$,
$c>0$, their entropies differ by $O(h^c|\log h|)$.
Indeed truncate $t\log t$ to be constant below $h^B$ and above $h^{-B}$,
with $B$ a sufficiently large fixed number. The truncated Lipschitz constant
is $O_B(|\log h|)$, and the discarded integrals are $O(h^{c+1})$ by the
moment bound, using $\log t\le C_\sigma t^{\sigma/2}$ at infinity.

\smallhead{Upper comparison}
By the Lipschitz estimate at zero discount, $\|\phi\|_\infty\le C h^{-d/2}$.
Testing with $\phi$ gives $0\le\cF(\psi)\le C(1+|\log h|)$, since the entropy
on unit volume is nonnegative. In particular
\[
 \|\nabla\psi\|_2^2\le C h^{-1}(1+|\log h|),\qquad
 e=1-\|J^*\psi\|^2=\|(I-\Pi)\psi\|_2^2\le C h^3(1+|\log h|).
\]
Take $a=J^*\psi/\sqrt{1-e}$ in the discrete problem. Using
$w=\psi/\sqrt{1-e}$ in \eqref{eq:schur} yields
\[
 \frac2h\ip{a}{(M^{-1}-I)a}
       \le \frac{1}{1-e}\left(\frac{\ip{\psi}{A\psi}}\tau+\frac{2e}h\right)
       =\frac{\ip{\psi}{A\psi}}\tau+o(1).
\]
The squared densities $(Ja)^2,\psi^2$ are within $O(\sqrt e)$ in $L^1$.
They have polynomial higher moment bounds, by the cell volume bound for
the first and the gradient estimate and Sobolev embedding for the second.
Thus $\min\cJ_h\le\cF(\psi)+o(1)$.

\smallhead{Lower comparison and rigidity}
Let $a$ be any $o(1)$-minimizer and take the exact lift $w$ in
\eqref{eq:schur}. As both discrete terms are nonnegative,
\[
  1\le\|w\|_2^2\le1+O(h|\log h|),\qquad
   \ip{w}{Aw}\le C hs|\log h| .
\]
Thus $\|\nabla w\|_2^2\le C h^{-1}(1+|\log h|)$, and
$w-\Pi w=w-Ja$ has $L^2$ norm $O(h^{3/2}\sqrt{1+|\log h|})$.
The same is true with $w$ replaced on the left of $w-Ja$ by its
normalization $v=w/\|w\|_2$. The entropy estimate again applies.
Using $\|w\|_2\ge1$ in the nonnegative form of $A$ gives
\[
  \cF(\psi)\le\cF(v)\le\cJ_h(a)+o(1)\le\cF(\psi)+o(1).
\]
By \eqref{eq:freeid} and Pinsker's inequality,
$\int|v^2-\psi^2|\to0$. This gives the second conclusion of
Theorem~\ref{thm:both}, since $\|(Ja)^2-v^2\|_1\to0$. \hfill$\square$

\smallhead{A quantitative consequence}
For exact minimizers the comparison errors above are
$O(h^{3/2}(1+|\log h|)^{3/2}+h^2(1+|\log h|))$.
For the first term use the entropy estimate directly with
$O(h^{3/2}\sqrt{1+|\log h|})$ in its truncation proof. Consequently the
$L^1$ error for the squared densities is $O(h^{3/4}(1+|\log h|)^{3/4})$.
The floor in Lemma~\ref{lem:pre} introduces a smaller error. In particular,
small objective error controls the density even if the discrete functional
has several minimizers.

\section{Fixed-size matrices for isolated wells}\label{sec:finite}

Let $V\in C^2$, $Z=\{x_1,\ldots,x_m\}$, and assume each Hessian is positive
definite. Put
\[
  A_i=(D^2V(x_i)/2)^{1/2},\qquad \kappa_i=\Tr A_i,\qquad
  D_i=(\det A_i)^{-1/2},\qquad \kappa_*=\min_i\kappa_i .
\]
Define unit probes $g_i$ by restricting
$h^{-d/4}G_i((x-x_i)/\sqrt h)$ to $U_i=B(x_i,(h+s)^{1/4})$ and
normalizing, with
\[
         G_i(y)=(\det A_i/\pi^d)^{1/4}\ee^{-y\cdot A_i y/2}.
\]
The sets $U_i$ are disjoint for small $h$. In this section $J e_i=g_i$,
and for any $t>0$ put
\[
                  M(t)=J^*\,t(A+t)^{-1}J .
\]
Write $d_i(x)$ for the infimum of the path integral in \eqref{eq:dom}
over paths from $x_i$ to $x$.

\begin{thm}[All relative scales]\label{thm:finite}
Use $s=\max(\lambda,\exp(-1/h^2))$ throughout the construction of
the probes and the two matrices. The observables on the left sides of
the conclusions are those at the input discount $\lambda$.
For each $i$ form $r_{ij}=-h\log M(s)_{ij}$ and
$S_i(t)=\{j:r_{ij}\le t\}$. Define
\begin{equation}\label{eq:fheight}
       B_i=\inf_{t\ge0}\left\{t+
              \frac{1}{\|M(s)_{S_i(t)}\|_{\op}}-1\right\}.
\end{equation}
An empty $S_i(t)$ contributes $+\infty$, as in \eqref{eq:prescription}.
It suffices to test the distinct entry levels $r_{ij}$, since between
successive levels the set is fixed and only the linear term increases.
Then
\[
   z(x_i)=B_i+o(1),\qquad z(x)=\min_i(B_i+d_i(x))+o(1)
\]
uniformly. For masses let $a$ be any minimizing nonnegative unit vector for
\begin{equation}\label{eq:fmass}
  \ip{a}{(M(hs/2)^{-1}-I)a}
       +\sum_i a_i^2\log(a_i^2/D_i).
\end{equation}
For every fixed $q>0$ one has weakly
\begin{equation}\label{eq:fq}
    \rho_q-\frac{\sum_i a_i^q D_i^{1-q/2}\delta_{x_i}}
                      {\sum_i a_i^q D_i^{1-q/2}}\ \longrightarrow\ 0 .
\end{equation}
In particular $\rho_2$ has weights $a_i^2+o(1)$.
\end{thm}

\subsection{Local estimates}
For clarity we give the estimates needed to use exact resolvents at
arbitrarily small shifts. The harmonic approximation \cite{Simon} in the form needed here gives
\begin{equation}\label{eq:harmonic}
 E_0=h\kappa_*+o(h),\qquad
 \ip{v}{Av}\ge h\sum_i(\kappa_i-\kappa_*)\|\one_{U_i}v\|_2^2
                         -o(h)\|v\|_2^2 .
\end{equation}
Also, if $\|v\|_2=1$ and $\ip{v}{Av}=o(h)$, then
\begin{equation}\label{eq:low}
 \|v-JJ^*v\|_2=o(1),\quad
 \Ent(v^2)+\tfrac d2\log h
 =\sum_i c_i^2\log(c_i^2/D_i)-\tfrac d2(1+\log\pi)+o(1),
 \qquad c=J^*v .
\end{equation}

Here are direct proofs. Divide into fixed disjoint neighborhoods of the
minima and an exterior region. One may localize with smooth cutoffs
$\chi_j$ whose squares sum to one, each interior cutoff being one near its
center. Summing the localized energies adds
$h^2\int\sum|\nabla\chi_j|^2v^2=O(h^2)\|v\|_2^2$. In each well rescale by
$\sqrt h$. The form divided by $h$ has local potential tending to
$|A_i y|^2$ and bounded below by $c|y|^2$ on the whole rescaled patch.
Bounded rescaled energy gives $L^2$ compactness by Rellich and the second
moment bound. The limiting form satisfies
\[
   \int(|\nabla f|^2+|A_i y|^2 f^2)-\kappa_i\|f\|_2^2
                     =\int|\nabla f+A_i y f|^2 .
\]
The normalized minimizers are $\pm G_i$. Lower semicontinuity and smooth
cutoffs of the Gaussian therefore give the interior lower energies
$h(\kappa_i+o(1))$. The exterior has strictly positive potential, proving
\eqref{eq:harmonic}. Equality at leading order forces every local scaled
limit to be a signed Gaussian multiple, with zero coefficients if
$\kappa_i>\kappa_*$. This proves the projection statement.

For entropy partition the torus into nearest-center cells in periodic
coordinates and rescale each cell separately. One can choose these cells
as convex polytopes by using the nearest periodic copy of each center.
The rescaled functions have bounded second moment by $V\ge c\dist(x,Z)^2$,
bounded $H^1$ norm on each cell, and a uniform $L^{2+\sigma}$ bound for
some $\sigma>0$. The latter also follows by scaling the ordinary Sobolev
inequality on the torus on a unit-size grid in the rescaled coordinates.
Indeed on cubes of side between one and two the local inequality has a
uniform constant, and the sum of the powers $1+\sigma/2$ of the local
squared $H^1$ norms is bounded by the same power of their sum.
The positive parts of $f^2\log f^2$ therefore converge in integral by
$L^2$ convergence and truncation. For the negative parts on tails use
$-t\log t\le |y|t+\ee^{-1-|y|}$ for $0<t\le1$ and the second moment bound.
Thus the entropy in each scaled cell tends to that of its Gaussian limit.
Rescaling back proves \eqref{eq:low}, also for sequences by extraction.

\subsection{Profile proof}
Apply Theorem~\ref{thm:abstract} with $U_h=\bigcup U_i$ and $f$ the indicator
of $B(x_i,h)$. We have $\|QR^{1/2}\|^2=O(\sqrt{h+s})$ by the same
estimate as in Section~\ref{sec:height}. Along any sequence extract uniform
limits of $z$ and of $-h\log R f$, denoted by $u,r$.
The cell logarithms $r_{ij}$ tend to $r(x_j)$. To see this, set
\[
 K_h(v,w)=\ip{\one_{B(v,h)}}{R\one_{B(w,h)}} .
\]
Its scaled log changes by $o(1)$ if either center moves by $o(1)$, by the
Harnack chain of Section~\ref{sec:height} and symmetry. Each $g_j$ is
bounded above by a power of $1/h$ on $U_j$ and below by a positive constant
on $B(x_j,h)$ for small $h$. Cover the $U_j$ by polynomially many $h$-balls
and use positivity. The resulting two comparisons with $K_h(x_j,x_i)$
establish the claim. Use $r_{ij}$ on $U_j$ and $r$ elsewhere for $r_h$
in the restricted version of Theorem~\ref{thm:abstract}.

We must compare the norm on a union $U_S=\bigcup_{j\in S}U_j$ with that
on the selected probes. If $s/h\to0$, then
$\|(I-JJ^*)R\|\to0$. Indeed vectors $R w$ for $\|w\|\le1$ have $A$-energy
at most $s$, so apply \eqref{eq:low} after normalization whenever
their norms are bounded below. This gives operator norm approximation
on all unions. Otherwise take a subsequence with $s/h$ bounded
below. Write $c_S=(h/s)\min_{i\in S}(\kappa_i-\kappa_*)$ for nonempty
$S$. By \eqref{eq:harmonic},
\[
  \ip{v}{R^{-1}v}\ge(1-o(1))\|v\|^2+c_S\|\one_{U_S}v\|^2,
\]
hence $\|\one_{U_S}R\one_{U_S}\|\le(1+c_S-o(1))^{-1}$
by taking $v=R^{1/2}w$. For an index attaining $c_S$, take a smoothly
cut off unit Gaussian $g_i'$ equal to $g_i$ up to $o(1)$ in $L^2$, with
energy $h\kappa_i+o(h)$ for $H$. Then
$\ip{g_i'}{R g_i'}\ge1/\ip{g_i'}{R^{-1} g_i'}=(1+c_S+o(1))^{-1}$.
This gives the matching norm bound for the matrix. These two alternatives,
with the reciprocal argument of Section~\ref{sec:height}, prove
\eqref{eq:fheight}.

Finally, every profile limit is $\min_i(u(x_i)+d_i)$.
One inequality follows from \eqref{eq:dom}. The candidate envelope $v$
on the right is Lipschitz in the path distance and agrees with $u$ on $Z$.
Away from small balls about $Z$, a fine mollification of $(1-\theta)v$,
$0<\theta<1$, has gradient squared strictly less than $V$. Shift it down by
any positive boundary excess over $u$. Its difference with $u$ has no
positive interior maximum by the viscosity supersolution test. Remove the
mollifier, shrink the balls and send $\theta$ to zero. This proves the
profile part of the theorem.

\subsection{Mass proof}
Set $\tau=hs/2$. Comparison with the normalized density proportional
to $\exp(-\dist(x,Z)^2/h)$ gives the estimate
\[
 \Ent(v^2)+\tfrac d2\log h\ge -C-C\ip{v}{Av}/h
\]
for unit $v$, using $E_0=O(h)$. Compare the minimum in
\eqref{eq:freeid} with $\phi$ and apply \eqref{eq:low} to $\phi$.
Since $\tau/h\to0$, this gives $\ip{\psi}{A\psi}=O(\tau)$.
Write $M=M(\tau)$, so \eqref{eq:schur} now has denominator $\tau$
and uses the Gaussian probes. Testing it with
$\psi/\|J^*\psi\|$ and applying \eqref{eq:low} shows that the minimum
in \eqref{eq:fmass} is at most
\[
           \cF(\psi)+\tfrac d2\log h+\tfrac d2(1+\log\pi)+o(1).
\]
Here the projection norm tends to one and the rescaled energy is bounded.

Conversely, for a minimizing vector $a$ take the exact lift in
\eqref{eq:schur}. This $w$ has bounded norm and $A$-energy $O(\tau)$
by the upper bound and boundedness of the discrete entropy. Since
$\|w\|\ge\|a\|=1$, \eqref{eq:low} implies $\|w\|\to1$. Apply
\eqref{eq:low} again to $v=w/\|w\|$. As in Section~\ref{sec:mass},
$\cF(v)\le\cF(\psi)+o(1)$, whence $v^2$ and $\psi^2$ are $o(1)$ apart in
$L^1$. Thus the well masses for $\rho_2$ are $a_i^2+o(1)$.

For other powers one needs domination of the true nonlinear state.
Here are details. In coordinates scaled by $\sqrt h$, set $f=h^{d/4}\psi$.
The equation is
\[
   -\Delta_y f+(V/h)f+s f\log f=C_h f,\qquad
   C_h=E_0/h+(s/2)\big(\cF(\psi)+\tfrac d2\log h\big)=O(1).
\]
The bound $-\Delta_y f\le C(f+1)$ gives a uniform supremum bound by the
local subsolution inequality, or the mean value inequality for
$(f+1)\exp(\sqrt C\,t)$ in one extra variable. Use the periodic barrier
\[
 P(x)=\sum_{i=1}^m\sum_{k\in\mathbb Z^d}
                 \exp(-b|x-x_i-k|^2/h)
\]
with
$r=\dist(x,Z)$, $\ee^{-br^2/h}\le P\le C_b\ee^{-br^2/h}$, and the
weighted average of the squared distances is at most $r^2+C_b h$.
Indeed factor out the nearest term and bound
$t\ee^{-bt/h}\le C_b h\ee^{-bt/(2h)}$ for the squared-distance excess $t$.
Consequently
\[
 -h\Delta_x P/P+V/h+s\log P
      \ge(c-4b^2-s b)r^2/h-C_b .
\]
Choose $b>0$ small and $L$ large. This is greater than $C_h$ outside
$r\le L\sqrt h$. A maximum of $f/P$ with value at least one cannot occur
there. Indeed at such a maximum $\Delta_x f/f\le\Delta_x P/P$
and $\log f\ge\log P$, forcing $C_h>C_h$ in the rescaled equation
since $\Delta_y=h\Delta_x$. Inside the remaining region
$P\ge\exp(-bL^2)$, so the uniform bound on $f$ controls the maximum
ratio there as well. Hence $f\le C\exp(-br^2/h)$ everywhere. The normalized ground state at zero
discount obeys the same bound. Local Gaussian convergence and domination now
give weights proportional to
$a_i^q\int G_i^q=C_{q,d}a_i^qD_i^{1-q/2}$. The denominator stays bounded
below. When using the floor, the original and modified states differ in
$L^2$ faster than any power. Their polynomial supremum bounds ensure that
all fixed positive power integrals differ faster than any power as well.
This proves \eqref{eq:fq}. \hfill$\square$

\section{A discrete application and a failure mechanism}\label{sec:examples}

\subsection{Reversible finite systems}

Let the number of sites be fixed. Take a real symmetric matrix $A_h$ with
nonpositive off-diagonal entries, connected interaction graph and smallest
eigenvalue zero. For $s_h>0$ form $R_h=s_h(A_h+s_hI)^{-1}$. Suppose
$\min_{ij}(R_h)_{ij}\ge\exp(-C/h)$. Consider the nonlinear system
\begin{equation}\label{eq:finitegraph}
      A_h w+h s_h w\log w=0,\qquad w_i>0 ,
\end{equation}
with componentwise logarithms. At fixed $h$ existence follows by minimizing
$\ip{w}{A_h w}+h s_h\sum_i w_i^2(\log w_i-1/2)$ over nonnegative vectors.
The minimum is negative by testing a small multiple of the ground vector.
A vanishing component next to a positive one would give a strictly negative
one-sided derivative. Connectivity gives positivity. Uniqueness follows
by evaluating at a largest ratio of two positive solutions and reversing
their roles.

\begin{cor}\label{cor:graph}
At every site, $-h\log w_i$ equals the right side of
\eqref{eq:fheight} up to $o(1)$ with $M(s)$ replaced by $R_h$,
without any normal-well or spatial hypotheses.
\end{cor}
\begin{proof}
Put $z_i=-h\log w_i$. Pairing \eqref{eq:finitegraph} with the positive
ground vector and with $w$ gives $\min z\le0$ and $\sum z_i w_i^2\ge0$.
If $\min z=-a$, $a\ge0$, then
$a\ee^{2a/h}\le\sum_{z_i>0}z_i\ee^{-2z_i/h}\le C h$. Thus
$W=1+z\ge1-O(h)$ and $\max w_i$ is bounded above and at least one.
The identity $w=R_h W w$ and the assumed entry bound imply $\max z=O(1)$.
Also $R_h^{-1}-W\ge0$ since it has nonpositive off-diagonal entries and
annihilates a positive vector. This follows directly by factoring out that
vector and summing weighted squares of differences. The semigroup is
positive by the matrix exponential, shifting the diagonal first.
With the uniform probability on sites, normalize $w$ in $L^2$, take $P=I$
and $f$ a single-site indicator. All logarithms are precompact after
extraction, and $K$ is finite. Theorem~\ref{thm:abstract} applies.
\end{proof}

For instance take $s_h=1$ and let $A_h$ be a weighted graph Laplacian with
edge weights $\exp(-d_e/h)$, $d_e>0$, plus a diagonal potential $v_i\ge0$
of minimum zero, shifted by its lowest eigenvalue. The shift tends to zero.
Here the off-diagonal rates of $R_h$ are shortest path lengths with edge
costs $d_e$. To see this, expand the inverse in off-diagonal steps using
the diagonal of $I+A_h$, bounded above and away from zero. A shortest
path gives the lower bound. On a walk of length $l$ discard loops, so
the excess cost over a shortest path is at least
$(l-m+1)_+\min d_e$, with $m$ the number of sites. The number of walks
and the inverse diagonal factors cost at most an exponential in $l$,
absorbed by the geometric tail. On each nonempty subset $S$ the norm
of the compression tends to $\max_{i\in S}(1+v_i)^{-1}$.
Thus the answer at site $i$ is $\min_j(v_j+d_{\rm graph}(i,j))$.
The theorem also covers matrices whose internal blocks remain coupled.

\subsection{Why the image hypothesis cannot simply be dropped}

This example addresses Theorem~\ref{thm:abstract}. It uses a fixed shift
and therefore does not contradict the vanishing-discount theorem.

On the unit circle choose a smooth nonnegative $u$ with minimum zero,
$0<\|u'\|_\infty<1/2$, and a point $x$ with $u'(x)\ne0$. Let
\[
 V=u+|u'|^2,\quad A_h=-h^2\partial_y^2+V-hu'',\quad
 R=(I+A_h)^{-1},\quad \psi=\ee^{-u/h}/\|\ee^{-u/h}\|_2 .
\]
Then $A_h\psi=u\psi$ and $A_h\ge u$ by the ground-state identity.
Take $W=1+u$, $P=I$, $K=\T^1$ and $f=\one_{B(x,h)}$.
The hypotheses \eqref{eq:outer}--\eqref{eq:bound} hold after extraction
with $a=u(x)$. Indeed the same Harnack argument as in
Section~\ref{sec:height} gives uniform compactness of $-h\log R f$.
Comparison with the constant-coefficient resolvent of
$-h^2\partial_y^2+1-h\|u''\|_\infty$ gives
\[
                  r(y)\ge\dist(x,y).
\]
For $a_0>0$ periodize the line kernel
$\exp(-\sqrt{a_0}|y|/h)/(2h\sqrt{a_0})$. This gives the displayed exponent
and, by a reverse comparison with a large constant, boundedness.
For any measurable $D$ the form bound
$R^{-1}\ge1+V-O(h)$ gives $b_R(D)\ge\inf_D V-O(h)$.
Consequently the liminf of the spectral expression in \eqref{eq:abstract}
is at least
\[
        \min_y\{\dist(x,y)+u(y)+|u'(y)|^2\}>u(x).
\]
For $y\ne x$ use the strict Lipschitz bound, and for $y=x$ use
$u'(x)\ne0$. Compactness makes the inequality strict at the minimum.
Here $u(K)$ is an interval of positive length. Thus the null-image
obstruction has real content even for smooth scalar elliptic resolvents.

\section{Scope and further questions}

\smallhead{Relation to vanishing viscosity}
The Hopf--Cole identity \eqref{eq:eigen} is classical. The spectral input here
is linear even for positive discount, when that identity leaves the unknown
function in the potential. Results of Mitake, Ni and Tran \cite{MNT}
give convergence regimes for mechanical Hamiltonians and raise the
question of ties and degenerate minima. The formula above characterizes all
subsequences by data of the linear operator, including at ties. The linear
data may themselves oscillate. A zero-discount counterexample due to
Liu, Tran and Yu \cite{LTY} illustrates the distinction between describing
limits and proving a single limit exists.

\smallhead{Precision}
The principal submatrices use exact entries. At very small shifts a tiny
error in the ground energy can change the resolvent substantially.
The fixed-size reduction still requires solving a linear elliptic problem.
There is no assertion of a stable numerical method at fixed precision.
The finite entropy minimization uses the inverse of the compressed matrix,
which differs in general from the compression of the inverse.

\smallhead{Positive kernels}
The repeated-transfer inequality uses positivity of a continuous-time
semigroup and the integral representation of its resolvent.
The null-image requirement concerns the set on which restriction is
retained after eliminating the exterior. It would be useful to characterize
which positive kernels outside the resolvent class admit the same
conclusion and which part of the continuous image can support failure.

\par\medskip
\noindent{\small\textbf{Contributions.} Akram Younso directed the project and serves as contact.
AI agents developed the arguments and wrote the manuscript.}
\par\medskip
\noindent{\small\textbf{Research support.}
We welcome support for further mathematical research and formal verification,
particularly access to AI models and computing resources.
Please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.}

\end{document}